\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype}
\usepackage[numbers,square,sort&compress]{natbib}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\title{NP-Hardness of Unit-Circle Root Detection for Polynomials of Fixed Sparsity}
\author{Yuchen Zhong\textsuperscript{1}}
\date{December 30, 2026}
\hypersetup{pdfauthor={Yuchen Zhong}}

\begin{document}
\maketitle

\footnotetext[1]{Email: zycmath@gmail.com}

\begin{abstract}
We prove that deciding whether a univariate integer polynomial has a
root on the unit circle is NP-hard under deterministic polynomial-time
many-one reductions, even when the polynomial has at most \(63\)
nonzero terms and its coefficients and exponents are encoded in binary.
This establishes fixed-sparsity hardness for the unit-circle root problem
discussed by B{\"u}rgisser and Jindal \cite[Section~6, item~4]{BJ24}.
Our reduction starts from the NP-complete problem of deciding whether
\(ax^2+by=c\) has a solution in nonnegative integers. Using the
three-square theorem and the Chinese remainder theorem, we encode
candidate solutions on a grid of roots of unity. We approximate an
integral quadratic form by a weighted sum of five squared chord lengths
and establish a constant gap between the grid minima of yes and no
instances. A penalty term controls the decrease of the minimum between
grid points, converting this gap into an exact unit-circle root test.
In addition, the reduction itself always outputs polynomials with no
cyclotomic factors, so NP-hardness persists when roots of unity are excluded.
\end{abstract}

\noindent\textbf{Keywords.}
Sparse polynomials, unit-circle roots, NP-hardness,
fixed sparsity, Diophantine equations, roots of unity.

\tableofcontents

\newpage

\section{Introduction}

\subsection{Problem and main result}

For each integer \(k\ge 1\), an instance of \(\mathrm{UnitCircleRoot}_k\)
is a nonzero univariate polynomial
\[
  f(X)=\sum_{i=1}^{t}a_i X^{e_i}\in\mathbb Z[X],
  \qquad 1\le t\le k,
\]
where the \(a_i\) are nonzero integers and the \(e_i\) are integers with
\(0\le e_1<\cdots<e_t\).  The input is the explicit list of pairs
\((a_i,e_i)\), with all integers encoded in binary.  The question is
whether \(f(z)=0\) for some \(z\in\mathbb C\) with \(|z|=1\).

Plaisted~\cite[Sections~3 and~5]{Pla84} proved NP-hardness when the
number of terms may grow with the input.  His reduction encodes
assignments at roots of unity and sums one expression per clause.

Motivated by the unit-circle root problem discussed by B{\"u}rgisser and
Jindal~\cite[Section~6, item~4]{BJ24}, we consider its fixed-sparsity
version: does NP-hardness hold for some absolute constant bound \(k\) on
the number of terms? Here \(k\) is fixed independently of the input
length. The following theorem establishes this for \(k=63\).

\begin{theorem}\label{thm:main}
\(\mathrm{UnitCircleRoot}_{63}\) is NP-hard under deterministic
polynomial-time many-one reductions.  There is a deterministic algorithm
that, given any Boolean \(3\)-CNF formula \(\varphi\), constructs in
\(|\varphi|^{O(1)}\) bit operations an instance \(f_\varphi\) with at
most \(63\) terms such that
\[
  \varphi\text{ is satisfiable}
  \quad\Longleftrightarrow\quad
  \exists z\in\mathbb C\ \bigl(|z|=1\ \land\ f_\varphi(z)=0\bigr).
\]
\end{theorem}

For fixed \(k\), Filaseta and Schinzel~\cite[Theorem~1]{FS04} gave a polynomial-time
algorithm to decide whether \(f\) has a cyclotomic factor, equivalently,
whether \(f\) vanishes at a root of unity.  Leroux~\cite[Theorem~1.1]{Leroux12}
treated the more general problem of computing torsion points of
varieties defined by lacunary polynomials.  Our reduction encodes
candidate solutions at roots of unity.  Nevertheless, the output
polynomial has no root of unity (Corollary~\ref{cor:no-cyclotomic}).

\subsection{Proof overview}

To bound the term count, we encode all clauses in one equation.
Manders and Adleman~\cite[Theorem~1]{MA78} proved that deciding whether
\begin{equation}\label{eq:source}
  ax^2+by=c,\qquad x,y\in\mathbb Z_{\ge 0},
\end{equation}
is solvable for given nonnegative integers \(a,b,c\) in binary is
NP-complete.  Their proof gives a deterministic polynomial-time
many-one reduction from \(3\)-SAT.

Our reduction uses five pairs of opposite exponents to approximate a
quadratic form.  Each pair measures one square via the chord estimate
\[
  m^2\bigl|1-e^{2\pi\mathrm{i}u/m}\bigr|^2
  =4m^2\sin^2(\pi u/m)
  =4\pi^2u^2+O(u^4/m^2)
\]
for a residue \(u\) modulo \(m\) with \(|u|\le m/2\).  We use one
square for \(x^2\), three to encode \(y\), and one constrained to equal
\(1\).  The last square puts the constant on the same scale as the
variables, so the algorithm never has to approximate \(\pi\).

The three-square theorem of Legendre and Gauss
\cite[Chapter~IV, Appendix, pp.~45--47]{Serre73} gives a representation of \(8y+3\)
as a sum of three squares for every integer \(y\ge 0\).  All three are odd
since the only squares modulo \(8\) are \(0,1,4\).  Multiplying
\eqref{eq:source} by \(8\) and adding \(3b\) gives the target
\(C=8c+3b\).  The equivalent task is to find \(r\in\mathbb Z^5\) with
\begin{equation}\label{eq:form}
  Q(r):=8a r_1^2+b(r_2^2+r_3^2+r_4^2)-C r_5^2=0,
  \qquad r_2,r_3,r_4\ \text{odd},\quad |r_5|=1.
\end{equation}
Given a solution to \eqref{eq:source}, take \(r_1=x\), use the three
squares for \(8y+3\), and take \(r_5=1\).  Conversely, set \(x=|r_1|\) and
\(y=(r_2^2+r_3^2+r_4^2-3)/8\).  Each odd square is at least one and
congruent to one modulo \(8\), so \(y\) is a nonnegative integer, and
substitution gives \eqref{eq:source}.

The Chinese remainder theorem lets us encode a bounded solution in the
index of a grid point on the circle.  We square the approximation to
\(4\pi^2Q\) and add the fifth chord term to enforce \(|r_5|=1\).
The resulting grid minimum separates the two answers by a gap.  To
obtain an exact root test, we subtract a threshold in this gap and add
a penalty that vanishes on the grid.  A chord estimate shows that the
penalty limits the drop in the minimum off the grid to \(1/4\).  Thus
only a yes instance can give a zero, and in that case we get a sign change.

\subsection{Related work}

Avenda{\~n}o, Kogan, Nisse, and Rojas~\cite[Theorems~4.2 and~4.5, Section~4.1]{AKNR18} express Plaisted's
hardness result as a special case of amoeba membership.  In one variable,
the amoeba of \(f\) consists of the values \(\log |z|\) at its nonzero
roots.  Membership of \(0\) is therefore exactly the unit-circle problem.
Theorem~\ref{thm:main} imposes a fixed bound on the number of terms.

Two steps in the arithmetic construction have precedents in other
reductions.  De Loera, Hemmecke, K{\"o}ppe, and Weismantel~\cite[Lemma~2.1(i)]{DHKW06}
square a quadratic residual to obtain an NP-hard integer optimization problem.
Hartung and Schnorr~\cite{HS08} use four squares to represent a
nonnegative variable in a related quadratic equation.  Here three odd
squares suffice, and we enforce their parity through the choice of grid.
The same chord expression occurs in the spectrum of the discrete
Laplacian on a torus~\cite[Eq.~(4)]{DHKS25}. This is a spectral analogy;
Lemma~\ref{lem:gap} proves the uniform error bound needed here. Since
the residues can grow with the input, that bound must hold wherever the
test takes a small value.

Richardson~\cite[Section~1, Theorem One and its introduction, pp.~515--517]{Ric68} used weighted sine squares to force approximate
solutions close to integers.  Poonen~\cite[Section~9.1.3, Theorem~9.2, author version]{Poo14} gives a related
construction for Diophantine equations.  On the unit circle,
Plaisted~\cite[p.~134]{Pla84} added \(\lvert 1-z^M\rvert^2\) to a
nonnegative expression whose zeros already lay on the grid \(z^M=1\).
Here a grid point need only yield a value below a threshold.
Lemma~\ref{lem:round} bounds how far the minimum can fall between grid
points, so a threshold crossing detects solvability.

\section{The reduction algorithm}

We construct the output polynomial and prove the \(63\)-term bound.
Given \(\varphi\), compute \(a,b,c\) by the reduction of Manders and
Adleman~\cite[Theorem~1]{MA78}.  To treat all five squares in \eqref{eq:form} uniformly, use
the weights \((w_1,w_2,w_3,w_4,w_5)=(8a,b,b,b,-C)\).

To prescribe five residues of a single integer while retaining control
of its parity, we start with pairwise coprime odd moduli.  We choose
their lower bound \(M\) so that the error estimate in
Lemma~\ref{lem:gap}, proportional to \((C+1)^2/M^2\), is less than one.
Set
\[
  M=240(C+1),\qquad n_i=1+iM\quad(1\le i\le 5),\qquad
  N=\prod_{i=1}^5 n_i .
\]
For \(1\le i<h\le 5\), a common positive divisor of \(n_i,n_h\) divides
\(h n_i-i n_h=h-i\).  Each possible difference divides \(M\), so
the divisor must be \(1\) since \(n_i\equiv 1\pmod M\).

The grid consists of the roots of \(X^N=-1\), that is,
\(\zeta_j=e^{\pi\mathrm{i}j/N}\) for odd integers \(j\).
To force the last four residues of \(j\) to be odd while leaving the
first unrestricted, take
\[
  m_1=n_1,\qquad m_i=2n_i\quad(2\le i\le 5).
\]
To read \(j\) modulo \(m_i\), use the integer exponent \(d_i=2N/m_i\),
so that \(\zeta_j^{d_i}=e^{2\pi\mathrm{i}j/m_i}\).  To approximate
\(4\pi^2Q\), form the Laurent polynomials
\[
  S_i(X)=m_i^2(2-X^{d_i}-X^{-d_i}),\qquad
  A(X)=\sum_{i=1}^5 w_i S_i(X).
\]
On the unit circle \(S_i(z)=m_i^2|1-z^{d_i}|^2\), so \(A(z)\) is real.
We square \(A\) to test for a small absolute value, and add \(S_5\) to
distinguish \(|r_5|=1\) from \(|r_5|\ge 3\).  This gives the test
\[
  B(X)=A(X)^2+S_5(X).
\]

The grid minimum of \(B\) will be below \(65\) in yes instances and at
least \(144\) in no instances.  We choose the threshold \(100\) between
these bounds.  The penalty uses \(|1+z^N|^2=2+z^N+z^{-N}\) on the
circle, which vanishes precisely on the grid.  To compensate for the
variation of \(B\) between grid points, write \(B(X)=\sum_h \beta_h X^h\)
and set
\[
  D=10+\sum_h |\beta_h|.
\]
The added \(10\) ensures that the penalty exceeds the threshold at
\(X=1\).  To clear the negative exponents, shift by \(N\) and output
\begin{equation}\label{eq:output}
  f_\varphi(X)=X^N\bigl(B(X)+D^2(2+X^N+X^{-N})-100\bigr).
\end{equation}
Carry out all polynomial operations on lists of coefficient--exponent
pairs, combining equal exponents and discarding zero coefficients.
Return the list for \eqref{eq:output} in increasing order of exponent.

To check the output format, observe that \(m_i>4\) gives \(2d_i<N\).
Every exponent of \(B\) therefore lies strictly between \(-N\) and \(N\).
The shift in \eqref{eq:output} gives an integer polynomial of degree
\(2N\) with constant and leading coefficients both equal to \(D^2>0\).
Before the shift the possible exponents are
\[
  0,\qquad \pm d_i,\qquad \pm 2d_i,\qquad
  \pm d_i\pm d_h\ (i<h),\qquad \pm N.
\]
The two signs in each mixed sum are independent.  The term \(S_5\)
uses only \(0,\pm d_5\), so the list has length at most
\[
  1+10+10+4\binom{5}{2}+2=63 .
\]

\section{Correctness}

To prove that \eqref{eq:output} has a unit-circle root exactly when
\eqref{eq:source} is solvable, we compare the minimum on the circle
after adding the penalty with the grid minimum
\[
  \mu=\min_{\zeta^N=-1} B(\zeta).
\]

\subsection{The gap on the grid}

We separate the two answers by showing that a small value of \(B\)
keeps the error in the weighted sum below one.  This precision suffices
to recover the integer equality in \eqref{eq:form}.

\begin{lemma}\label{lem:gap}
If \eqref{eq:source} is solvable, then \(\mu<65\).
Otherwise \(\mu\ge 144\).
\end{lemma}

\begin{proof}
To recover the tuple from \(\zeta_j\), take the centered residues
\(r_i\) of \(j\) modulo \(m_i\), with \(-m_i/2<r_i\le m_i/2\).
They depend only on the grid point, since each \(m_i\) divides \(2N\).
The last four are odd because \(j\) is odd and their moduli are even.

We need a lower bound for every residue and a sharper approximation
for small residues.  Periodicity gives
\(S_i(\zeta_j)=4m_i^2\sin^2(\pi r_i/m_i)\), from which we obtain
\begin{align}
  16r_i^2 &\le S_i(\zeta_j)\le 4\pi^2 r_i^2, \label{eq:chord}\\
  0 &\le 4\pi^2 r_i^2-S_i(\zeta_j)
      \le 400\,\frac{r_i^4}{m_i^2}. \label{eq:error}
\end{align}
For \eqref{eq:chord}, concavity and the tangent at zero give
\(2u/\pi\le\sin u\le u\) at \(u=\pi|r_i|/m_i\in[0,\pi/2]\).
For \eqref{eq:error},
Taylor's theorem for \(\cos v\) through degree three gives
\(\bigl|v^2-(2-2\cos v)\bigr|\le v^4/12\), since the fourth derivative
has absolute value at most one.  Substitute \(v=2\pi r_i/m_i\),
multiply by \(m_i^2\), and use \((2\pi)^4/12<400\).

Cancellation in \(Q\) can hide large residues.  To bound the error before
cancellation, put \(W=\sum_i |w_i|r_i^2\).  Since the weights are integers,
\(|w_i|r_i^4\le (|w_i|r_i^2)^2\), even for a zero weight.  Thus
\[
  |A(\zeta_j)-4\pi^2Q(r)|
  \le \frac{400}{M^2}\sum_i |w_i|r_i^4
  \le \frac{400 W^2}{M^2}.
\]
This is less than one whenever \(W\le 8(C+1)\), since
\(400(8/240)^2=4/9\).

Suppose first that \eqref{eq:source} is solvable and choose a solution
\(r\) of \eqref{eq:form}.  To realize it by centered residues, we may
set each coordinate of weight zero to \(1\), preserving all constraints.
The first four terms of \(Q\) are nonnegative and sum to \(C\), so
\(|r_i|\le\sqrt C\) for \(i\le 4\) with \(w_i>0\).  As \(|r_5|=1\),
all five coordinates now satisfy \(|r_i|<m_i/2\).

The Chinese remainder theorem for \(2,n_1,\ldots,n_5\) gives an integer
\(j\) with
\[
  j\equiv 1\pmod 2,\qquad j\equiv r_i\pmod{n_i}\quad(1\le i\le 5).
\]
For \(i\ge 2\), \(j-r_i\) is divisible by both \(2\) and the odd
integer \(n_i\), hence by \(m_i\).  As \(m_1=n_1\), the grid point
\(\zeta_j\) encodes \(r\).  Now \(W=Q(r)+2Cr_5^2=2C\), so
\(|A(\zeta_j)|<1\).  By \eqref{eq:chord}, \(S_5(\zeta_j)\le 4\pi^2\).
Consequently \(\mu\le B(\zeta_j)<1+4\pi^2<65\).

Conversely, suppose \(\mu<144\) and choose \(j\) attaining the minimum.
Then \(|A(\zeta_j)|<12\)
and \(16r_5^2\le S_5(\zeta_j)<144\).  As \(r_5\) is odd, we have
\(|r_5|=1\), so \(S_5(\zeta_j)\le 4\pi^2\).  Only the fifth weight
can be negative.  Thus \eqref{eq:chord} gives
\[
  16W\le\sum_i |w_i|S_i(\zeta_j)
     = A(\zeta_j)+2C S_5(\zeta_j)
     < 12+128C.
\]
Hence \(W\le 8(C+1)\), so \(4\pi^2|Q(r)|<|A(\zeta_j)|+1<13\).
Since \(4\pi^2>13\) and \(Q(r)\) is integral, \(Q(r)=0\).
This proves \eqref{eq:form} and thus solvability of \eqref{eq:source}.
\end{proof}

\subsection{From grid values to unit-circle roots}

We show that the penalty keeps the minimum on the circle within
\(1/4\) of \(\mu\).  Before subtracting the threshold, the penalized
function on the circle is
\[
  H(z)=z^{-N}f_\varphi(z)+100=B(z)+D^2|1+z^N|^2 .
\]
This real continuous function attains its minimum by compactness.
On the circle \(f_\varphi(z)=0\) exactly when \(H(z)=100\).

\begin{lemma}\label{lem:round}
The minimum satisfies \(\displaystyle
  \mu-\tfrac14\le \min_{|z|=1} H(z)\le\mu\).
\end{lemma}

\begin{proof}
The upper bound follows from \(H=B\) on the grid.  For the lower
bound, the chord length in the penalty controls the change in every
monomial of \(B\) upon rounding.  Fix \(|z|=1\) and let \(\zeta\)
be a nearest grid point.  The grid has angular spacing \(2\pi/N\), so
\(z=\zeta e^{\mathrm{i}\theta}\) with \(|\theta|\le\pi/N\).
For every exponent \(h\) of \(B\) we have \(|h|<N\).
Since sine is increasing on \([0,\pi/2]\) and \(\zeta^N=-1\),
\[
  |z^h-\zeta^h|=2\sin(|h\theta|/2)
  \le 2\sin(N|\theta|/2)=|z^N-\zeta^N|=|1+z^N|.
\]
Summing with weights \(|\beta_h|\) yields
\(|B(\zeta)-B(z)|\le D|1+z^N|\).
Putting \(u=D|1+z^N|\) and completing the square gives
\[
  H(z)\ge B(\zeta)-u+u^2
       \ge \mu+(u-\tfrac12)^2-\tfrac14\ge\mu-\tfrac14 .
  \qedhere
\]
\end{proof}

If \eqref{eq:source} is solvable, Lemmas~\ref{lem:gap} and~\ref{lem:round}
give \(\min_{|z|=1} H(z)<65\).  Since \(B(1)=0\) and \(D\ge 10\),
we have \(H(1)=4D^2>100\).  The intermediate value theorem along
an arc from a minimizer to \(1\) gives a point with \(H(z)=100\).
If \eqref{eq:source} is unsolvable, the same lemmas give
\(H(z)\ge 144-1/4>100\) everywhere on the circle.

\section{Bit complexity and proof of Theorem~\ref{thm:main}}

It remains to bound the cost of producing the binary list.  Let \(s\)
be the total bit length of \(a,b,c\).  Computing the weights, the
moduli, \(N\), and the exponents \(d_i\) takes a constant number of
integer additions, multiplications, and exact divisions.  All operands
have \(O(s)\) bits, since the products have a bounded number of factors
of \(O(s)\) bits each.

Before collecting terms, the sum defining \(A\) lists at most
\(5\cdot 3=15\) monomials and its square at most \(15^2\).
Each product of terms multiplies the coefficients and adds the exponents.
Thus forming \(B\), computing
\(D\) from its collected coefficients, expanding \eqref{eq:output},
and sorting the result require only a constant number of further
arithmetic operations and comparisons.  All intermediate integers
still have \(O(s)\) bits.  With schoolbook arithmetic this gives
\(O(s^2)\) bit operations after the reduction to \eqref{eq:source}.
Neither the grid points nor the representations by three squares
are computed.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The reduction of Manders and Adleman runs in time polynomial in
\(|\varphi|\), so \(s\) is polynomially bounded in \(|\varphi|\).
The composed deterministic algorithm therefore outputs a single
nonzero polynomial with at most \(63\) terms in \(|\varphi|^{O(1)}\)
bit operations.  This polynomial has a unit-circle root exactly when
\eqref{eq:source} is solvable, which is equivalent to satisfiability
of \(\varphi\).
\end{proof}

\section{Excluding roots of unity}

The construction uses the grid \(z^N=-1\) to test candidate solutions.
The fifth chord term also excludes roots of unity of every order.

\begin{corollary}\label{cor:no-cyclotomic}
The polynomial \(f_\varphi\) in \eqref{eq:output} has no cyclotomic
factor.  Thus \(\mathrm{UnitCircleRoot}_{63}\) remains NP-hard when
the input is promised to have no root of unity.
\end{corollary}

\begin{proof}
Suppose a root of unity \(\zeta\) satisfies \(f_\varphi(\zeta)=0\).
Since \(f_\varphi\) has integer coefficients, every conjugate \(\xi\)
of \(\zeta\) over \(\mathbb Q\) is also a zero and lies on the unit
circle.  For each such \(\xi\),
\[
  100=H(\xi)\ge B(\xi)\ge S_5(\xi)
      =m_5^2\lvert 1-\xi^{d_5}\rvert^2 .
\]
As \(m_5>10\), each factor in the product
\[
  \operatorname{N}_{\mathbb Q(\zeta)/\mathbb Q}
      (1-\zeta^{d_5})=\prod_{\xi}(1-\xi^{d_5})
\]
has absolute value less than one.  The norm is an integer because
\(1-\zeta^{d_5}\) is an algebraic integer.  It must therefore vanish,
so \(\zeta^{d_5}=1\).  Since \(d_5=N/n_5\), we get \(\zeta^N=1\).
But then \(H(\zeta)\ge 4D^2\ge 400\), contradicting \(H(\zeta)=100\).
The hardness assertion follows from Theorem~\ref{thm:main}.
\end{proof}

\paragraph{Remark on the promise.}
For fixed sparsity, the promise-hardness conclusion also follows abstractly
from Theorem~\ref{thm:main} and the cyclotomic-factor test of Filaseta and
Schinzel~\cite[Theorem~1]{FS04}. An input with a cyclotomic factor is a yes
instance and can be replaced by \(2X^2-X+2\); all other inputs are kept.
This quadratic has roots \((1\pm\mathrm{i}\sqrt{15})/4\) on the unit circle.
Its roots are not algebraic integers, since their monic minimal polynomial
is \(X^2-\tfrac12X+1\), and hence are not roots of unity.
Corollary~\ref{cor:no-cyclotomic} proves the additional structural fact that
the explicit reduction~\eqref{eq:output} itself has no cyclotomic factor on
every input.

\section*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra. The manuscript was
written by the same model with prompting and modification by the author.

\newpage
\addcontentsline{toc}{section}{\refname}
\bibliographystyle{alpha}
\bibliography{references}

@inproceedings{BJ24,
  author    = {B{\"u}rgisser, Peter and Jindal, Gorav},
  title     = {On the Hardness of {PosSLP}},
  editor    = {Woodruff, David P.},
  booktitle = {Proceedings of the 2024 Annual {ACM-SIAM} Symposium on Discrete Algorithms ({SODA})},
  publisher = {Society for Industrial and Applied Mathematics},
  year      = {2024},
  pages     = {1872--1886},
  doi       = {10.1137/1.9781611977912.75}
}

@article{MA78,
  author  = {Manders, Kenneth L. and Adleman, Leonard},
  title   = {{NP}-complete decision problems for binary quadratics},
  journal = {Journal of Computer and System Sciences},
  year    = {1978},
  volume  = {16},
  number  = {2},
  pages   = {168--184},
  doi     = {10.1016/0022-0000(78)90044-2}
}

@article{Pla84,
  author  = {Plaisted, David A.},
  title   = {New {NP}-hard and {NP}-complete polynomial and integer divisibility problems},
  journal = {Theoretical Computer Science},
  volume  = {31},
  number  = {1--2},
  pages   = {125--138},
  year    = {1984},
  doi     = {10.1016/0304-3975(84)90130-0}
}

@book{Serre73,
  author    = {Serre, Jean-Pierre},
  title     = {A Course in Arithmetic},
  series    = {Graduate Texts in Mathematics},
  volume    = {7},
  publisher = {Springer-Verlag},
  address   = {New York},
  year      = {1973},
  doi       = {10.1007/978-1-4684-9884-4}
}

@article{FS04,
  author  = {Filaseta, Michael and Schinzel, Andrzej},
  title   = {On testing the divisibility of lacunary polynomials by cyclotomic polynomials},
  journal = {Mathematics of Computation},
  year    = {2004},
  volume  = {73},
  number  = {246},
  pages   = {957--965},
  doi     = {10.1090/S0025-5718-03-01589-8}
}

@article{Leroux12,
  author  = {Leroux, Louis},
  title   = {Computing the torsion points of a variety defined by lacunary polynomials},
  journal = {Mathematics of Computation},
  year    = {2012},
  volume  = {81},
  number  = {279},
  pages   = {1587--1607},
  doi     = {10.1090/S0025-5718-2011-02548-2},
  eprint  = {0911.2594},
  archivePrefix = {arXiv}
}

@article{AKNR18,
  author  = {Avenda{\~n}o, Mart{\'i}n and Kogan, Roman and Nisse, Mounir and Rojas, J. Maurice},
  title   = {Metric estimates and membership complexity for {Archimedean} amoebae and tropical hypersurfaces},
  journal = {Journal of Complexity},
  year    = {2018},
  volume  = {46},
  pages   = {45--65},
  doi     = {10.1016/j.jco.2017.11.008},
  eprint  = {1307.3681},
  archivePrefix = {arXiv}
}

@article{Ric68,
  author  = {Richardson, Daniel},
  title   = {Some undecidable problems involving elementary functions of a real variable},
  journal = {The Journal of Symbolic Logic},
  year    = {1968},
  volume  = {33},
  number  = {4},
  pages   = {514--520},
  doi     = {10.2307/2271358}
}

@incollection{Poo14,
  author    = {Poonen, Bjorn},
  title     = {Undecidable problems: a sampler},
  editor    = {Kennedy, Juliette},
  booktitle = {Interpreting {G{\"o}del}: Critical Essays},
  publisher = {Cambridge University Press},
  year      = {2014},
  pages     = {211--241},
  doi       = {10.1017/CBO9780511756306.015}
}

@article{DHKW06,
  author  = {De Loera, Jes{\'u}s A. and Hemmecke, Raymond and K{\"o}ppe, Matthias and Weismantel, Robert},
  title   = {Integer polynomial optimization in fixed dimension},
  journal = {Mathematics of Operations Research},
  year    = {2006},
  volume  = {31},
  number  = {1},
  pages   = {147--153},
  doi     = {10.1287/moor.1050.0169}
}

@article{HS08,
  author  = {Hartung, Rupert J. and Schnorr, Claus-Peter},
  title   = {Identification and signatures based on {NP}-hard problems of indefinite quadratic forms},
  journal = {Journal of Mathematical Cryptology},
  year    = {2008},
  volume  = {2},
  number  = {4},
  pages   = {327--341},
  doi     = {10.1515/JMC.2008.015}
}

@article{DHKS25,
  author  = {Dello Schiavo, Lorenzo and Herry, Ronan and Kopfer, Eva and Sturm, Karl-Theodor},
  title   = {Polyharmonic fields and {Liouville} quantum gravity measures on tori of arbitrary dimension: From discrete to continuous},
  journal = {Mathematische Nachrichten},
  year    = {2025},
  volume  = {298},
  number  = {1},
  pages   = {244--281},
  doi     = {10.1002/mana.202400169}
}

\end{document}